\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,hyperref,fancyhdr}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,
 citecolor=blue!45!black,urlcolor=blue!45!black,
 pdftitle={Fixed-sample zero-free bounds for bounded-batch discovery},
 pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\Var}{\operatorname{Var}}\newcommand{\ind}{\mathbf1}
\newcommand{\dK}{d_{\mathrm K}}\newcommand{\calZ}{\mathcal Z}
\newcommand{\Normal}{\mathcal N(0,1)}
\title{Fixed-sample zero-free bounds for bounded-batch discovery}
\author{Christopher D. Long}
\date{2 December 2026\\[3pt]\small Research draft}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For discovery after exactly $n$ independent random batches, we prove that
the moment generating function is zero-free on $|z|<1/(4W)$ when each
batch has total species weight at most $W$. The proof replaces the
independent batch clocks of the Poissonized model by cliques of mutually
exclusive choices. A harmonic normal-approximation theorem of
Michelen and Sahasrabudhe then gives a uniform Kolmogorov bound
$CW\log(n+2)/s_n$, where $s_n^2$ is the actual fixed-sample variance.
The statements allow a countable species space, arbitrary overlap,
independent batches with different laws, and signed weights under an
absolute-weight bound. For iid batches, nonnegative weights, and at most $B$ positive-weight
species per batch, an entropy inequality for incidence histories and an even-order
Hoeffding variance bound improve the rate to $CW\log(B+2)/s_n$. In
particular iid singleton and pair batches have the optimal order at all
variance scales. We also prove uniform operator bounds for the canonical
Hoeffding kernels. For the larger signed and nonidentical class the optimal
order follows when $s_n^2\ge\eta nW^2$, with a constant depending on
$\eta>0$. A
two-community construction with batches of size two rules out any
universal zero-free sector about the entire positive real axis for the
probability generating function. This obstruction does not disprove the
conjectured optimal rate $CW/s_n$. A cardinality-independent constant for iid batches with nonnegative weights and an
optimal bound for the full signed, nonidentical class remain open.
\end{abstract}

\section{Results and scope}\label{sec:results}
Let $\mathcal S$ be countable, let $A_1,\ldots,A_n$ be independent random
finite subsets of $\mathcal S$, and let $h_i\in\R$ be deterministic weights.
The batch laws need not agree. Assume $n\ge1$, $W>0$, and
\begin{equation}\label{eq:budget}
 \sum_{i\in A_k}|h_i|\le W\quad\hbox{almost surely},\qquad 1\le k\le n.
\end{equation}
Define
\[
 D_{h,n}=\sum_{i\in\bigcup_{k=1}^n A_k}h_i,
 \qquad s_{h,n}^2=\Var D_{h,n},
 \qquad F_{h,n}(z)=\E e^{zD_{h,n}}.
\]
In particular, $|D_{h,n}|\le nW$, so $F_{h,n}$ is entire. For unweighted
discovery with $|A_k|\le B$, take $h_i=1$ and $W=B$. Write $d_{\mathrm K}$
for Kolmogorov distance and $Z\sim\Normal$.

\begin{theorem}[Fixed-sample zero-free disk]\label{thm:disk}
Under \eqref{eq:budget},
\begin{equation}\label{eq:disk}
 F_{h,n}(z)\ne0\qquad\left(|z|<\frac1{4W}\right).
\end{equation}
The disk is uniform in $n$, the batch laws, the number of species, and the
overlap pattern.
\end{theorem}

\begin{theorem}[A uniform rate with a logarithmic factor]\label{thm:lograte}
There is an absolute constant $C<\infty$ such that, whenever $s_{h,n}>0$,
\begin{equation}\label{eq:lograte}
 \dK\left(\frac{D_{h,n}-\E D_{h,n}}{s_{h,n}},Z\right)
 \le \min\left\{1,\frac{CW\log(n+2)}{s_{h,n}}\right\}.
\end{equation}
Consequently, for a sequence of such models, possibly with changing laws,
weights, and sample sizes, $s_{h,n}/[W\log(n+2)]\to\infty$ implies
asymptotic normality.
\end{theorem}

The normal-approximation input is the harmonic-function method of
Michelen--Sahasrabudhe \cite[Lemma~4.1 and Corollary~9.3]{MS}.
Section~\ref{sec:harmonic} supplies all model-specific hypotheses, including
a bounded-support argument that avoids a lattice assumption. A direct
application of their polynomial disk theorem would instead give
$CB\log(nB)/s_n$ in the unweighted case. Scaling by $W$ before applying
the harmonic argument gives \eqref{eq:lograte}.

The companion paper \cite{LongOptimal} proves the optimal-order
Poissonized bound $150W/\sqrt{V_h}$ for nonnegative weights. The present
fixed-sample result uses its own categorical representation and the
actual variance $s_{h,n}^2$; it does not condition a scalar Poissonized
normal approximation. The iid mean and residual-variance corrections in
\cite[Section~7]{LongQuantitative} are compatible with this result, but
do not by themselves prove \eqref{eq:lograte} or remove its logarithm.

\subsection*{Fixed cardinality and the remaining uniform target}
For iid nonnegative-weight batches with unrestricted cardinality, we have
not proved the uniform
bound
\begin{equation}\label{eq:target}
 \dK\left(\frac{D_{h,n}-\E D_{h,n}}{s_{h,n}},Z\right)
 \le\min\{1,CW/s_{h,n}\}.
\end{equation}
Section~\ref{sec:criterion} gives an explicit sufficient analytic estimate
for this target. Theorem~\ref{thm:card} below establishes it for iid
nonnegative weights and any fixed bound on positive-weight cardinality,
including pairs, with a constant depending only on that bound. Section~\ref{sec:hoeffding} proves an additional
operator bound, but does not assert that separate bounds on individual
Hoeffding orders control all their mixed cumulants. Section~\ref{sec:sector}
disproves a full-sector strengthening of \eqref{eq:disk}; it supplies no
counterexample to \eqref{eq:target}.

\section{An independence polynomial with categorical cliques}
\label{sec:cliques}
For a finite graph $G$ with activities $(\lambda_v)$, set
\[
 \calZ_G=\sum_{I\subseteq V(G):\ I\text{ independent}}
                  \prod_{v\in I}\lambda_v,
 \qquad \calZ_\varnothing=1.
\]
Every induced subgraph retains the original activities.

\begin{lemma}[Complex activities opposite disjoint cliques]\label{lem:cliques}
Suppose $V(G)=L\sqcup R$, $L$ is independent, and the induced graph on $R$
is a disjoint union of cliques. Give $i\in L$ activity $u_i\in\C$ and
$j\in R$ activity $w_j\ge0$. Suppose $0\le r_i<1$ satisfy
\begin{equation}\label{eq:arcsin}
 |u_i|\le r_i,\qquad
 \alpha_j:=\sum_{i\in N_G(j)\cap L}\arcsin r_i<\frac\pi4
 \quad(j\in R).
\end{equation}
Then $\calZ_G\ne0$. For every induced subgraph $H$ and vertex $v$ in $H$,
the ratio
\[
 R_v(H)=\lambda_v\frac{\calZ_{H-v-N_H(v)}}{\calZ_{H-v}}
\]
is defined and obeys
\begin{equation}\label{eq:ratios}
 |R_i(H)|\le r_i\quad(i\in L),\qquad
 \operatorname{Re}R_j(H)\ge0\quad(j\in R).
\end{equation}
\end{lemma}
\begin{proof}
We prove all assertions simultaneously by induction on the number of
vertices. The class of graphs in the statement is closed under taking
induced subgraphs. Assume the assertions for proper induced subgraphs
of a nonempty graph, again called $G$. In particular all proper-subgraph
partition functions used below are nonzero.

Fix $i\in L$ and list its neighbors as $j_1,\ldots,j_d$. The deletion
identity $\calZ_H=\calZ_{H-v}(1+R_v(H))$, successively applied to proper
subgraphs, gives
\[
 R_i(G)=u_i\prod_{\ell=1}^d(1+R_{j_\ell}(G-i-\{j_1,\ldots,j_{\ell-1}\}))^{-1}.
\]
Every factor in the denominator has modulus at least one by induction.
This proves the left inequality in \eqref{eq:ratios}.

Next fix $j\in R$ and let $C$ be its clique in $G[R]$. Put $H=G-C$.
For $k\in C$, define
\[
 q_k=\frac{\calZ_{H-(N_G(k)\cap L)}}{\calZ_H}.
\]
Delete these left neighbors one at a time within $H$. The resulting
telescoping expression for $q_k$ is a product of factors $(1+R_i)^{-1}$
in proper induced subgraphs. The elementary disk estimate
$|\arg(1+\zeta)|\le\arcsin r$ for $|\zeta|\le r<1$ yields
\[
 |\arg q_k|\le\alpha_k<\pi/4.
\]
There are no edges between distinct right cliques. Partitioning by the
at-most-one occupied vertex in $C$ therefore gives the exact identity
\begin{equation}\label{eq:clique-ratio}
 R_j(G)=\frac{w_jq_j}{1+\sum_{k\in C\setminus\{j\}}w_kq_k}.
\end{equation}
The denominator is in the open cone $|\arg z|<\pi/4$, which is convex
and contains the positive real axis. If $w_j>0$, the numerator is in the
same cone, so the ratio has argument strictly between $-\pi/2$ and
$\pi/2$. If $w_j=0$, the ratio is zero. This proves the right inequality
in \eqref{eq:ratios}.

For a left vertex, $|R_v(G)|<1$; for a right vertex,
$\operatorname{Re}(1+R_v(G))\ge1$. Thus $1+R_v(G)\ne0$ in either case.
The deletion identity proves $\calZ_G\ne0$, completing the induction.
\end{proof}

\begin{remark}
The angle budget is $\pi/4$, rather than the $\pi/2$ budget for the
bipartite lemma of \cite{LongOptimal}. In \eqref{eq:clique-ratio} both
the numerator and the denominator can rotate. Controlling each in the
$\pi/4$ cone keeps their quotient in the right half-plane. No degree
bound is placed on a species vertex.
\end{remark}

\section{From categorical choices to fixed-sample discovery}
\label{sec:representation}
First restrict to a finite species set $J$, intersecting each batch with
$J$. Each draw then has a finite law $\mu_k$ on subsets $C\subseteq J$;
empty choices are retained. For a positive parameter $M$, construct a
graph with left vertices $J$ and one right clique for each draw $k$.
The vertices in that clique are its supported options $(k,C)$, with
activities $M\mu_k(C)$. Join $(k,C)$ to each species in $C$. Assign
activity $u_i$ to left vertex $i$. Summing first over the left set gives
\begin{equation}\label{eq:finiteM}
 \calZ_M(\boldsymbol u)
 =\sum_{S\subseteq J}\left(\prod_{i\in S}u_i\right)
    \prod_{k=1}^n\left[1+M\Pp(A_k\cap S=\varnothing)\right].
\end{equation}
Consequently,
\begin{align}
 \lim_{M\to\infty}\frac{\calZ_M(\boldsymbol u)}{(1+M)^n}
 &=\sum_{S\subseteq J}\left(\prod_{i\in S}u_i\right)
           \prod_{k=1}^n\Pp(A_k\cap S=\varnothing)\notag\\
 &=\E\prod_{i\in J}(1+u_iY_i)=:Z_J(\boldsymbol u),
 \label{eq:absence}
\end{align}
where $Y_i$ indicates that species $i$ is absent after all $n$ draws.
Both the coefficient convergence and the convergence on compact sets
are immediate from the finite sum. Independence of the draws is exactly
what justifies the product of avoidance probabilities.

\begin{proof}[Proof of Theorem~\ref{thm:disk}]
For $|z|<1/(4W)$ put
\[
 u_i(z)=e^{-zh_i}-1,\qquad r_i=e^{|z||h_i|}-1.
\]
Species that never occur may be discarded. Every other species has
$|h_i|\le W$. For $0\le a\le1/4$,
$e^a-1\le2a$ and $\arcsin(e^a-1)\le(\pi/2)(e^a-1)\le\pi a$.
Thus $|u_i(z)|\le r_i<1$ and, for each supported option $C$,
\[
 \sum_{i\in C}\arcsin r_i
 \le\pi|z|\sum_{i\in C}|h_i|
 \le\pi|z|W<\pi/4.
\]
Lemma~\ref{lem:cliques} proves that
$\calZ_M(\boldsymbol u(z))/(1+M)^n$ is nonzero throughout this disk,
for every $M>0$. Its locally uniform limit in \eqref{eq:absence} is
one at $z=0$. Hurwitz's theorem shows that this limit is nonzero throughout
the disk. On the finite species set,
\[
 \E e^{zD_{h,n}^{(J)}}
   =e^{z\sum_{i\in J}h_i}\,Z_J((e^{-zh_i}-1)_{i\in J}),
\]
which proves the assertion there.

Take an increasing finite exhaustion $J\uparrow\mathcal S$.
The truncated discoveries tend almost surely to $D_{h,n}$ and are
bounded in absolute value by $nW$. Their MGFs converge locally uniformly
on $\C$, for example by dominated convergence applied to the supremum
on any compact $z$-set. A second application of Hurwitz, again using
the value one at zero, proves \eqref{eq:disk} on the countable space.
\end{proof}

\section{A harmonic bound using the support scale}\label{sec:harmonic}
We record precisely the external analytic inputs. For $R>1$, set
\[
 S_R(\delta)=\{q:R^{-1}\le|q|\le R,\ |\arg q|\le\delta\},
\]
and let $S_R^*(\delta)$ be the two radial ends $|q|\in\{R^{-1},R\}$.
A real harmonic function $u$ is symmetric if $u(\bar q)=u(q)$, and
weakly positive if $u(|q|)\ge u(q)$. It is $b$-decreasing on a region if
\[
 u(\rho e^{i\theta_1})-u(\rho e^{i\theta_2})\ge-b
 \quad(0\le\theta_1\le\theta_2)
\]
whenever the two points belong to that region.

Michelen--Sahasrabudhe \cite[Lemma~4.1]{MS} prove that a symmetric,
weakly positive harmonic $u$ on a neighborhood of $S_R(\delta)$ is
$b$-decreasing on $S_r(\delta/2)$ if $R>r>1$ and
\begin{equation}\label{eq:MS-boundary}
 (r/R)^{1/\delta}\max_{S_R^*(\delta)}|u|\le3b/8.
\end{equation}
Their Corollary~9.3 states that, for a random variable with standard
deviation $\sigma$, a harmonic $b$-decreasing logarithmic potential
$u(q)=\log|\E q^Y|$ on $B(1,\epsilon)$ gives Kolmogorov error
$O((\epsilon\sigma)^{-1})$ if
\begin{equation}\label{eq:MS-cumulants}
 \sum_{j\ge2}\frac{|\kappa_j(Y)|}{j!}
                   (\epsilon/32)^j>b.
\end{equation}
These analytic statements apply to real-valued variables with exponential
moments, using a logarithm branch near one; see also \cite[Section~12]{MS}.

\begin{lemma}[Bounded support and a fixed MGF disk]\label{lem:harmonic}
Let $Y\in[0,N]$ almost surely, where $N\ge1$, and let
$\sigma^2=\Var Y>0$. If $\E e^{zY}\ne0$ for $|z|<1/4$, then
\begin{equation}\label{eq:abstract-log}
 \dK((Y-\E Y)/\sigma,Z)
 \le\min\{1,C\log(N+2)/\sigma\}
\end{equation}
for an absolute constant $C$.
\end{lemma}
\begin{proof}
Let $K(z)=\log\E e^{zY}$ be the analytic branch with $K(0)=0$.
On $|z|<1/4$, the modulus inequality gives
$\operatorname{Re}K(z)\le N\max(\operatorname{Re}z,0)<N/4$.
Apply Harnack's inequality to the positive harmonic function
$H(z)=N/4-\operatorname{Re}K(z)$, for which $H(0)=N/4$.
On $|z|\le1/8$, it gives $H(z)\le3N/4$, and hence
\begin{equation}\label{eq:harnack}
 |\operatorname{Re}K(z)|\le N/2\qquad(|z|\le1/8).
\end{equation}
Use the principal logarithm and put
$f(q)=\E q^Y=\exp K(\log q)$ and $u(q)=\log|f(q)|$ near one.
This $u$ is harmonic, symmetric, and weakly positive; the last property
follows from $|\E q^Y|\le\E|q|^Y$.

Choose
\[
 R=e^{1/16},\quad r=e^{1/32},\quad
 \delta=\frac1{64\log(2N+2)},\quad \epsilon=\delta/4.
\]
The whole sector $S_R(\delta)$ satisfies $|\log q|<1/8$, with room to
spare, so \eqref{eq:harnack} bounds $|u|$ there by $N/2$. Moreover,
\[
 (r/R)^{1/\delta}\max_{S_R^*(\delta)}|u|
 \le\frac{N}{2(2N+2)^2}\le\frac1{32}<\frac38.
\]
The input \eqref{eq:MS-boundary} with $b=1$ proves that $u$ is
1-decreasing on $S_r(\delta/2)$. The disk $B(1,\epsilon)$ lies inside
that sector: its angular deviation is at most $2\epsilon=\delta/2$,
and its radial range lies between $e^{-1/32}$ and $e^{1/32}$.

If $\sigma>64/\epsilon$, the $j=2$ term alone gives
\[
 \sum_{j\ge2}\frac{|\kappa_j(Y)|}{j!}(\epsilon/32)^j
 \ge\frac{\sigma^2\epsilon^2}{2048}>1.
\]
Apply \eqref{eq:MS-cumulants} to obtain $C/(\epsilon\sigma)$.
If $\sigma\le64/\epsilon$, enlarge the absolute constant and use
$d_{\mathrm K}\le1$. Since $\epsilon^{-1}=256\log(2N+2)$, this proves
\eqref{eq:abstract-log}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lograte}]
For nonnegative weights, apply Lemma~\ref{lem:harmonic} to
$Y=D_{h,n}/W\in[0,n]$. Theorem~\ref{thm:disk} gives the required disk,
and $\sigma=s_{h,n}/W$. For signed weights use
$Y=(D_{h,n}+nW)/W\in[0,2n]$. Translation multiplies the MGF by a nonzero
exponential and does not change the standardized distribution. Since
$\log(2n+2)\le2\log(n+2)$, the same conclusion holds after adjusting $C$.
\end{proof}

\section{Operator bounds for the iid Hoeffding kernels}
\label{sec:hoeffding}
This section assumes iid draws and nonnegative weights. It supplies
additional variance-sensitive structure, without claiming the optimal rate.
Let $p_i=\Pp(i\in A_1)$, $q_i=1-p_i$, and
$\xi_i(A)=\ind_{\{i\in A\}}-p_i$. Initially take finitely many species.
Let $\mathcal H=L_0^2(\mu)$ be the real Hilbert space of centered
square-integrable functions of one batch. For $1\le k\le n$, define the
canonical symmetric kernel in $\mathcal H^{\otimes k}$ by
\begin{equation}\label{eq:kernel}
 H_k=(-1)^{k+1}\sum_i h_iq_i^{n-k}\xi_i^{\otimes k}.
\end{equation}
As usual a zero-th power is one, including at $q_i=0$.
Expanding the species-absence products gives the orthogonal decomposition
\begin{equation}\label{eq:Hoeffding}
 D_{h,n}-\E D_{h,n}
 =\sum_{k=1}^n\sum_{\substack{J\subseteq[n]\\|J|=k}}H_k(A_J),
 \qquad
 s_{h,n}^2=\sum_{k=1}^n\binom nk\|H_k\|_2^2.
\end{equation}
Orthogonality follows by conditioning on a coordinate in the symmetric
difference of two subsets. The first kernel is a centered function whose
range has length at most $W$.

\begin{proposition}[Every nontrivial flattening is bounded]\label{prop:flatten}
For $2\le k\le n$ and $1\le r<k$, regard $H_k$ as an operator from
$\mathcal H^{\otimes r}$ to $\mathcal H^{\otimes(k-r)}$. Then
\begin{equation}\label{eq:flatten}
 \|H_k\|_{r\to k-r}
 \le W\sup_i p_i^{k/2}q_i^{n-k},\qquad
 \sqrt{\binom nk}\,\|H_k\|_{r\to k-r}\le W.
\end{equation}
These inequalities and \eqref{eq:Hoeffding} extend to the countable species
space by $L^2$ limits.
\end{proposition}
\begin{proof}
Species with $p_i=0$ contribute nothing and are discarded. For $r\ge1$
and $g\in\mathcal H^{\otimes r}$, define
\[
 (T_rg)_i=\sqrt{h_i}\,p_i^{-r/2}
                    \langle g,\xi_i^{\otimes r}\rangle.
\]
Canonicality in every coordinate gives
\[
 \langle g,\xi_i^{\otimes r}\rangle
   =\E\left[g(A_1,\ldots,A_r)
                    \prod_{a=1}^r\ind_{\{i\in A_a\}}\right].
\]
Cauchy--Schwarz, followed by independence of these $r$ batches, implies
\begin{align*}
 \|T_rg\|_{\ell^2}^2
 &\le\sum_i h_i\E\left[g^2
                    \prod_{a=1}^r\ind_{\{i\in A_a\}}\right]\\
 &=\E\left[g^2\sum_{i\in\bigcap_{a=1}^r A_a}h_i\right]
 \le W\|g\|_2^2.
\end{align*}
Thus $\|T_r\|\le\sqrt W$. The flattening of \eqref{eq:kernel} factors,
up to its sign, as
\[
 T_{k-r}^*\operatorname{diag}(p_i^{k/2}q_i^{n-k})T_r.
\]
This proves the first inequality. For every $p\in[0,1]$,
\[
 \binom nk p^k(1-p)^{2(n-k)}
 \le\binom nk p^k(1-p)^{n-k}\le1,
\]
which proves the second.

For a countable space, boundedness by $nW$ gives $L^2$ convergence of
truncated discoveries. Orthogonal Hoeffding projections are continuous
in $L^2$, so each kernel converges in Hilbert--Schmidt norm, hence also
in every flattening operator norm. Pass to the limit in the inequalities.
\end{proof}

\begin{corollary}[Summable operator bounds across orders]\label{cor:summable}
For $2\le k\le n$, put
$a_k=\sqrt{\binom nk}\max_{1\le r<k}\|H_k\|_{r\to k-r}$.
Then
\[
 a_k\le W(2/3)^{k/2}+2W2^{-n/2}.
\]
In particular, for every fixed $a\ge0$ there is a finite constant $C_a$
such that $\sum_{k=2}^n k^a a_k\le C_aW$, uniformly in $n$ and the law.
\end{corollary}
\begin{proof}
Split the species at $p_i=1/2$. On the low-probability part,
with $q=1-p\ge1/2$,
\[
 \binom nk p^kq^{2(n-k)}
 =(1+q)^{-k}\Pp\{\operatorname{Bin}(n,1-q^2)=k\}
 \le(2/3)^k.
\]
Proposition~\ref{prop:flatten} therefore gives the first term. The
high-probability species have total weight at most $2W$, because
$\sum_i h_ip_i=\E\sum_{i\in A_1}h_i\le W$.
The rank-one kernel $\xi_i^{\otimes k}$ has every flattening norm
$\|\xi_i\|_2^k=(p_iq_i)^{k/2}$. Thus the triangle inequality gives
\begin{align*}
 \sqrt{\binom nk}\,\|H_k^{\rm high}\|_{r\to k-r}
 &\le\sum_{p_i>1/2}h_iq_i^{n/2}
       \sqrt{\binom nk p_i^kq_i^{n-k}}\\
 &\le2W2^{-n/2}.
\end{align*}
Combine the two parts. The series $\sum_{k\ge2}k^a(2/3)^{k/2}$
converges, and $2^{-n/2}\sum_{k=2}^n k^a$ is uniformly bounded.
\end{proof}

An operator norm controls contractions of a fixed kernel. It is not the
Hilbert--Schmidt norm in the variance identity, and is not a bound for
all mixed contractions across different values of $k$. Although
Corollary~\ref{cor:summable} sums these operator bounds with any fixed
polynomial weight, a variance-sensitive bound for the mixed contractions
themselves remains to be proved. No such estimate
is assumed in Theorems~\ref{thm:disk}--\ref{thm:lograte}.

\section{A full zero-free sector is impossible}\label{sec:sector}
The sector theorem of \cite[Theorem~1.4]{MS} removes the logarithm under
a stronger hypothesis than a disk. That hypothesis fails uniformly here.

\begin{theorem}[Two-community sector obstruction]\label{thm:sector}
There is no $c>0$ such that the probability generating function of every
iid fixed-sample discovery count with batch bound $B$ is zero-free for
$w\ne0$ with $|\arg w|<c/B$. This fails already with $B=2$.
\end{theorem}
\begin{proof}
Fix $M\ge3$ and two disjoint communities of $M$ species each. One draw
chooses a community with probability $1/2$, then a uniformly random
unordered pair within it. Let $G_{M,n}(w)=\E w^{D_n}$. We prove the
locally uniform polynomial limit
\begin{equation}\label{eq:root-limit}
 2^{2n}G_{M,n}(2^{-n/M}z)\longrightarrow z^{2M}+2z^M
 \qquad(n\to\infty,\ M\text{ fixed}).
\end{equation}

For a subset with $a$ species from the first community and $b$ from the
second, the probability that one batch stays inside it is
\[
 q_{a,b}=\frac{\binom a2+\binom b2}{2\binom M2}.
\]
Writing $x=a/M$, $y=b/M$, one has
\begin{equation}\label{eq:capacity}
 q_{a,b}\le\frac{x^2+y^2}{2}\le2^{x+y-2}.
\end{equation}
For the first inequality use
$a(a-1)/(M(M-1))\le(a/M)^2$. For the second fix $s=x+y$.
If $0\le s\le1$, the largest possible $x^2+y^2$ is $s^2$, and
$s^2\le2^{s-1}$: on $(0,1]$, the logarithm of their ratio has positive
derivative $2/s-\log2$ and is zero at one. If $1\le s\le2$, put
$u=s-1$. The largest possible sum is $1+u^2\le2^u$, because
$\log(1+u^2)$ is convex on $[0,1]$ and lies below its endpoint chord.
Equality in \eqref{eq:capacity} is possible only at
\[
 (a,b)=(M,0),(0,M),(M,M).
\]

The event that the observed union equals a given subset $T$ implies
that every draw stays in $T$. Summing over all subsets of size $d$ and
using strictness in \eqref{eq:capacity} shows
\[
 2^{2n-nd/M}\Pp(D_n=d)\longrightarrow0
 \quad(d\notin\{M,2M\}).
\]
There are only finitely many subsets for fixed $M$. Every species has
incidence probability $1/M$, so a union bound gives
$\Pp(D_n<2M)\le2M(1-1/M)^n\to0$. Finally, all draws choosing one fixed
community has probability $2^{-n}$; conditional on this event that
community is fully covered with probability tending to one. The two
such events give $\Pp(D_n=M)=2^{1-n}(1+o(1))$. Any other union of size
$M$ has capacity strictly below $1/2$ and contributes an exponentially
smaller amount. This proves \eqref{eq:root-limit} coefficientwise,
hence locally uniformly.

The nonzero roots of the limit are simple. In particular,
$\zeta_M=2^{1/M}e^{i\pi/M}$ is a simple root. Rouch\'e's theorem on a
small circle about it yields a root $w_{M,n}$ of $G_{M,n}$ with
\begin{equation}\label{eq:smallangle}
 w_{M,n}\sim2^{-(n-1)/M}e^{i\pi/M}.
\end{equation}
Given $c>0$, choose $M>2\pi/c$ and then $n$ large. The root has
$|\arg w_{M,n}|<c/2=c/B$, as required.
\end{proof}

\begin{remark}[The obstruction does not refute the optimal rate]
For fixed $M$, put $q=1-1/M$. Individual absences give
$\E(2M-D_n)=2Mq^n$. Every pair of distinct species has joint absence
probability $\rho^n$ with $\rho<q$. Since $M$ is fixed, higher factorial
moments of the number absent are $o(q^n)$. Consequently
\[
 \Var D_n\sim2Mq^n,\qquad \kappa_3(D_n)\sim-2Mq^n.
\]
The untilted variance tends to zero, making \eqref{eq:target} vacuous.
The corresponding MGF roots satisfy
$\log w_{M,n}=-(n-1)(\log2)/M+i\pi/M+o(1)$ and are far from zero.
Thus they are consistent with Theorem~\ref{thm:disk}. Exponentially
tilting this count does not produce another iid batch model by definition;
such a tilt cannot be used without proof to construct a rate counterexample.
\end{remark}

\section{What would remove the logarithm?}\label{sec:criterion}
\begin{proposition}[A sufficient actual-variance estimate]\label{prop:criterion}
Consider a class of models covered by Theorem~\ref{thm:disk}.
Suppose there are absolute $A,a>0$ such that every model in the class
satisfies, with $D=D_{h,n}$ and $s^2=\Var D>0$,
\begin{equation}\label{eq:missing-mgf}
 \log\E e^{\theta(D-\E D)}\le A s^2\theta^2
 \qquad (\theta\in\R,\ |\theta|\le a/W).
\end{equation}
Then the optimal-order conclusion \eqref{eq:target} holds throughout
that class, with a constant depending only on $A,a$.
\end{proposition}
\begin{proof}
Put $c_0=\min(a/2,1/8)$, $r=c_0/W$, and let $K$ be the analytic
logarithm of the centered MGF on the zero-free disk. On $|z|\le r$,
the modulus inequality and \eqref{eq:missing-mgf} give
$\operatorname{Re}K(z)\le A s^2r^2$. Since $K(0)=0$, the positive
harmonic function $A s^2r^2-\operatorname{Re}K(z)$ bounds the Fourier
coefficients on the radius-$r$ circle. Explicitly, for $k\ge2$,
\[
 \frac{|\kappa_k(D)|}{k!}\le2A s^2r^{2-k}.
\]
For $k\ge3$ these are variance-linear cumulant bounds with scale
$W/c_0$. Summing the Taylor remainder for $K(it/s)$ up to
$|t|\le sr/[16(A+1)]$ bounds it by $C_A|t|^3/(sr)$ and by $t^2/4$.
Thus the characteristic-function difference is at most
$C_A|t|^3e^{-t^2/4}/(sr)$ in that range. Esseen smoothing, as used in
\cite[Section~5]{LongOptimal}, gives $C_A/(sr)=C(A,a)W/s$.
Use the trivial bound one when this exceeds one.
\end{proof}

\begin{corollary}[Optimal order when variance is proportional to sample size]
\label{cor:nondegenerate}
Fix $\eta>0$. For the models of Theorem~\ref{thm:disk} satisfying
$s_{h,n}^2\ge\eta nW^2$, there is a constant $C_\eta$, independent of
the remaining parameters, such that
\[
 \dK\left(\frac{D_{h,n}-\E D_{h,n}}{s_{h,n}},Z\right)
 \le\min\{1,C_\eta W/s_{h,n}\}.
\]
\end{corollary}
\begin{proof}
With all other draws fixed, changing one batch changes a nonnegative
weighted discovery by at most $W$, or a signed discovery by at most
$2W$. The successive Doob differences therefore have conditional ranges
of length at most $W$ or $2W$, respectively. The conditional Hoeffding
lemma and iteration give, for every real $\theta$,
\[
 \log\E e^{\theta(D-\E D)}
 \le nW^2\theta^2/8\quad\hbox{or}\quad nW^2\theta^2/2.
\]
Under the variance assumption this is \eqref{eq:missing-mgf} with
$A=1/(8\eta)$ or $1/(2\eta)$ and, for example, $a=1$.
Apply Proposition~\ref{prop:criterion}.
\end{proof}

Inequality \eqref{eq:missing-mgf} is a sufficient condition, not a
proved input for the full fixed-sample class. The corollary covers a
specified regime and does not control the dependence on $\eta$ as it
tends to zero. The Poissonized real MGF bound controls its
Poissonized variance. Its signed residual after removing the sample-count
direction is a different random variable. Likewise, a bounded-difference
estimate with proxy $nW^2$ or a self-bounding estimate with proxy
$W\E D$ cannot simply replace $s^2$ in \eqref{eq:missing-mgf}.
Michelen--Sahasrabudhe \cite[Theorem~11.4]{MS} show that a disk hypothesis
alone can require a logarithm for general distributions; removing it here
requires additional batch structure.

\begin{lemma}[Harmonic transfer with a variance proxy]\label{lem:variance-proxy}
Let $X$ be centered with $\sigma^2=\Var X>0$. Suppose its MGF is
analytic and nonzero on $|z|<r_0$ and
$\log\E e^{\theta X}\le A\sigma^2\theta^2$ on $|\theta|\le a$.
Then for an absolute $C$, writing $\rho=\min\{a,r_0/2\}$,
\[
 \dK(X/\sigma,Z)\le
 \min\{1,C\log(A+2)/(\rho\sigma)\}.
\]
\end{lemma}
\begin{proof}
Scale $Y=\rho X$ and $\tau^2=\rho^2\sigma^2$.
Let $K$ denote the analytic logarithm of the MGF of $Y$, with $K(0)=0$.
The modulus inequality gives $\operatorname{Re}K\le A\tau^2$ on
$|z|\le1$. Harnack's inequality for $A\tau^2-\operatorname{Re}K$
gives $|\operatorname{Re}K|\le 2A\tau^2$ on $|z|\le1/2$.
Use \eqref{eq:MS-boundary}--\eqref{eq:MS-cumulants} with the symmetric,
weakly positive $u(q)=\operatorname{Re}K(\log q)$, $R=e^{1/4}$,
$r=e^{1/8}$, $\delta=d/\log(A+2)$, $\epsilon=\delta/4$, and
$b=\tau^2\epsilon^2/4096$. A sufficiently small absolute $d>0$
puts $S_R(\delta)$ inside $|\log q|<1/2$ and
$B(1,\epsilon)$ inside $S_r(\delta/2)$, and ensures
\[
 (r/R)^{1/\delta}\,2A\tau^2
 = 2A(A+2)^{-1/(8d)}\tau^2\le3b/8.
\]
Indeed $A+2\ge2$, and $\log^2(A+2)\le(A+2)^2$, while
$2^{3-1/(8d)}/d^2\to0$ as $d\downarrow0$. The variance term in
\eqref{eq:MS-cumulants} equals $\tau^2\epsilon^2/2048>b$.
The cited harmonic bound gives $C/(\epsilon\tau)$.
\end{proof}

\section{An iid bound in terms of batch cardinality}\label{sec:iid-card}

\begin{theorem}\label{thm:card}
Suppose the draws are iid, $h_i\ge0$, and at most $B\ge1$ positive-weight
species occur in any supported batch. With $D=D_{h,n}$ and $s^2=\Var D$,
there are absolute $c,C>0$ such that
\begin{align}
 \log\E e^{\theta(D-\E D)}&\le CBs^2\theta^2
                         &&(|\theta|\le c/W),\label{eq:card-mgf}\\
 \dK((D-\E D)/s,Z)&\le \min\{1,CW\log(B+2)/s\}
                         &&(s>0).\label{eq:card-rate}
\end{align}
Thus iid weighted singleton and pair discovery has rate $CW/s$ at every
positive variance, with no restriction on the pair graph or the draw law.
The statistic here counts first discoveries after exactly $n$ draws.
\end{theorem}

\begin{lemma}[Product bound for incidence histories]\label{lem:incidence-entropy}
For independent batches on finitely many species let $H_i$ denote the
binary hit history of species $i$ across all draws. Suppose $b_i>0$ and
$\sum_{i\in C}b_i\le1$ for each supported option of each draw. For real
functions $g_i$ of the individual histories,
\begin{equation}\label{eq:history-holder}
 \log\E\exp\Big(\sum_i g_i(H_i)\Big)
 \le \sum_i \frac{b_i}{7}\log\E\exp\Big(\frac7{b_i}g_i(H_i)\Big).
\end{equation}
\end{lemma}
\begin{proof}
Write $K(Q\mid P)$ for relative entropy and
$d(x,y)=x\log(x/y)-x+y$, with the usual endpoint limits. For
one batch let $p_i$ and $x_i$ be hit probabilities under the reference
law $P$ and an arbitrary $Q\ll P$. Given option $C$, output $i\in C$
with probability $b_i$, assigning remaining probability to a dummy.
Data processing and $d\ge0$ give
$\sum_i b_i d(x_i,p_i)\le K(Q\mid P)$. When $p_i\le1/2$,
\[
 d(1-x_i,1-p_i)\le (x_i-p_i)^2/(1-p_i)\le 4d(x_i,p_i).
\]
The first bound follows from $\log u\le u-1$, the second from
$\partial_x^2d(x,p)=1/x\ge1$ on $(0,1]$.
For $p_i>1/2$ use data processing separately on each hit bit and
$\sum_{p_i>1/2} b_i\le 2\sum_i b_i p_i\le2$.
Adding the two bounds proves
$\sum_i b_i K(\mathrm{Ber}(x_i)\mid\mathrm{Ber}(p_i))\le7K(Q\mid P)$.

For an arbitrary joint law $Q$ absolutely continuous with respect to
the independent draw law $P$, apply this last inequality to each next
batch conditional on the full past under $Q$. Conditioning only on the
past of species $i$ mixes the corresponding Bernoulli laws, decreasing
their average relative entropy by convexity. The chain rule now gives
$\sum_i b_i K(Q_{H_i}\mid P_{H_i})\le7K(Q\mid P)$.
The variational formula for the log MGF applied to each marginal and
then to the full law proves \eqref{eq:history-holder}. This is the
entropy duality underlying Brascamp--Lieb inequalities \cite{CCE};
the one-batch channel supplies the incidence-specific hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:card}]
Start with finitely many species, discarding zero weights and zero hit
probabilities. For $n=1$ the statistic is a single variable in $[0,W]$,
and the ordinary bounded-variable MGF estimate proves \eqref{eq:card-mgf}.
Assume $n\ge2$. Write $p_i=\Pp(i\in A_1)$, $q_i=1-p_i$, and
$X_i=\sum_{j=1}^n\ind_{\{i\in A_j\}}$. Put
$L=\{i:p_i\le1/2,\ np_i\le2\}$ and set
\[
 u_i=\begin{cases}n(n-1)p_i^2,&i\in L,\\ q_i^n,&i\notin L.\end{cases}
\]
First we show that for an absolute $c_1>0$,
\begin{equation}\label{eq:even-diagonal}
 s^2\ge c_1\sum_i h_i^2u_i.
\end{equation}
Put $m=2\lfloor n/2\rfloor$. Condition on the first $n-m$ draws, and
apply \eqref{eq:Hoeffding} to the remaining $m$ draws with weights of
already discovered species set to zero. At every even order the cross
terms in the squared kernel norm are nonnegative, since they contain
even powers of single-draw covariances and nonnegative weights. Keep
the diagonal terms of even order $k\ge2$ and average over the initial
draws. As $\|\xi_i\|_2^2=p_iq_i$, their total lower bound is
\begin{align}
 s^2&\ge\sum_i h_i^2 q_i^{n-m}
   \sum_{\substack{2\le k\le m\\k\ {\rm even}}}
        \binom mk q_i^{2(m-k)}(p_iq_i)^k\notag\\
 &=\frac12\sum_i h_i^2q_i^n[1+(1-2p_i)^m-2q_i^m].
 \label{eq:even-diagonal-exact}
\end{align}
On $L$ the $k=2$ term equals $h_i^2\binom m2p_i^2q_i^{n+m-2}$.
Here $q_i^{2n}\ge e^{-4np_i}\ge e^{-8}$ and
$\binom m2\ge n(n-1)/6$. On the complementary set,
$q_i^m\le\max(1/4,e^{-4/3})$ since $m\ge2n/3$, and
$(1-2p_i)^m\ge0$. These estimates prove \eqref{eq:even-diagonal}.

Define $R_i=(X_i-1)_+$ on $L$ and $R_i=\ind_{\{X_i=0\}}$ off $L$.
There is an absolute $K$ with
\begin{equation}\label{eq:one-remainder}
 \log\E e^{t(R_i-\E R_i)}\le K u_i t^2\qquad(|t|\le1).
\end{equation}
Indeed the left side is at most
$t^2\E[R_i^2e^{R_i}]/2$ by Taylor's inequality and $\log v\le v-1$.
On $L$, $R_i^2\le X_i(X_i-1)$ and the binomial factorial moment gives
\[
 \E[X_i(X_i-1)e^{X_i}]
 =n(n-1)p_i^2 e^2(1+p_i(e-1))^{n-2}\le u_i e^{2+2(e-1)}.
\]
Off $L$ the required expectation is $e q_i^n$.

Let $R=\sum_i h_iR_i$ and
$b_i=\tfrac12\max\{h_i/W,1/B\}$. Every batch has $b$-weight at most one.
Also $7h_i/b_i\le14W$ and $7/b_i\le14B$. Applying
\eqref{eq:history-holder} to $g_i=\theta h_i(R_i-\E R_i)$ and then
\eqref{eq:one-remainder} and \eqref{eq:even-diagonal} yields
\[
 \log\E e^{\theta(R-\E R)}\le C B s^2\theta^2
 \qquad(|\theta|\le1/(14W)).
\]
Taking $\theta\to0$ shows $\Var R\le C B s^2$.
Now $D=T+\sum_{i\notin L}h_i-R$, where
$T=\sum_{j=1}^n\sum_{i\in A_j\cap L} h_i$ is a sum of independent
variables in $[0,W]$. Thus $\Var T\le 2s^2+2\Var R\le C B s^2$.
For each centered summand $U$ the scalar Taylor bound gives
$\log\E e^{tU}\le e t^2\E U^2/2$ when $|t|W\le1$.
Independence for $T$ and Cauchy--Schwarz for the two centered factors
$T,-R$ give \eqref{eq:card-mgf}, for example with $c=1/28$.
For countably many species apply this finite conclusion to an exhaustion;
$0\le D^{(J)}\le nW$ ensures convergence of variances and MGFs.

Applying Lemma~\ref{lem:variance-proxy} to the centered statistic,
with $r_0=1/(4W)$, $a=c/W$ and $A=CB$, proves \eqref{eq:card-rate}.
\end{proof}

\begin{corollary}[An unrestricted-cardinality variance condition]\label{cor:effective-proxy}
For iid batches with nonnegative weights, $n\ge2$, and no cardinality bound,
use $u_i$ from the proof of Theorem~\ref{thm:card}. Write $U=W\sum_i h_i u_i$.
Then for absolute $c,C>0$,
\begin{align*}
 \log\E e^{\theta(D-\E D)}&\le C(s^2+U)\theta^2 &&(|\theta|\le c/W),\\
 \dK((D-\E D)/s,Z)&\le\min\{1,CW\log(2+U/s^2)/s\} &&(s>0).
\end{align*}
In particular, $U\le K s^2$ gives the rate $C\log(2+K)W/s$.
\end{corollary}
\begin{proof}
Choose $b_i=h_i/W$ for positive weights in \eqref{eq:history-holder}.
Then $7h_i/b_i=7W$, and \eqref{eq:one-remainder} bounds the log MGF
of the centered $R$ by $CU\theta^2$. The same independent-sum argument
for $T$ and Lemma~\ref{lem:variance-proxy} give the result.
Here $u_i\le 2np_i$ on $L$ and also off $L$ because there $np_i\ge1$.
Thus $U\le 2nW^2$ and finite-species exhaustion is justified.
\end{proof}

For singleton, unweighted urns, Hwang and Janson \cite{HJ} previously
proved a uniform local limit theorem. Theorem~\ref{thm:card} allows
overlap within a draw and unequal weights. The loss in
\eqref{eq:card-mgf} comes from comparing the entropy estimate, which
charges each marginal a reciprocal incidence weight, with the even-order
diagonal variance. Keeping positive off-diagonal terms in
\eqref{eq:even-diagonal-exact}'s lower-bound argument may improve this
comparison. Signed weights can reverse those cross terms; nonidentical
laws can introduce products of covariances with different signs even at
even orders. The proof gives neither extension.

\begin{proposition}[The target order cannot be improved uniformly]
\label{prop:lower}
There are iid models with batch bound $B$, $s_n/B\to\infty$, and
\[
 \dK((D_n-\E D_n)/s_n,Z)\ge\frac{B}{16s_n}.
\]
Thus $B/s_n$ is a necessary order for a uniform fixed-sample theorem.
\end{proposition}
\begin{proof}
Choose uniformly among $m$ disjoint batches, each of size $B$, and take
$n=m$. Then $D_n=BK_m$, where $K_m$ is the number of occupied boxes in
$m$ uniform singleton draws into $m$ boxes. Its elementary indicator
variance formula gives
\[
 \Var K_m=mq_m(1-q_m)+m(m-1)(r_m-q_m^2)
 \sim m(e^{-1}-2e^{-2}),
\]
where $q_m=(1-1/m)^m$ and $r_m=(1-2/m)^m$.
In particular $s_n/B\to\infty$. Chebyshev's inequality places at least
$3/4$ of the mass of $D_n$ in an interval of length $4s_n$. Such an
interval contains at most $4s_n/B+2$ points of the lattice $B\mathbb Z$.
The largest atom is therefore at least $3/[4(4s_n/B+2)]$.
Any jump of mass $p$ has Kolmogorov distance at least $p/2$ from a
continuous distribution. For $s_n\ge B$, the asserted bound follows.
\end{proof}

\section*{Verification and research status}
The repository includes deterministic finite calculations for the
categorical partition identity, induced-subgraph ratios, harmonic
parameters, and the two-community coefficient limit. Exact rational tests
also compare the even-order variance lower bound with union-state
enumeration and check the product inequality for nonmonotone histories. They supplement
the proofs and do not certify nonvanishing on a continuum, infinite-space
limits, or universal normal-approximation inequalities. The separate
internal proof audit records the iid theorem and the unresolved
cardinality-independent, signed, and nonidentical cases. No peer-review, formal-verification, or exhaustive priority claim
is made for this research draft.


\begin{thebibliography}{9}
\small\raggedright
\bibitem{CCE}
E.~A.~Carlen and D.~Cordero-Erausquin, \emph{Subadditivity of the entropy and its relation to Brascamp--Lieb type inequalities}, \href{https://doi.org/10.1007/s00039-009-0001-y}{Geom. Funct. Anal. \textbf{19} (2009), 373--405}. \url{https://arxiv.org/abs/0710.0870v2}.
\bibitem{HJ}
H.-K.~Hwang and S.~Janson, \emph{Local limit theorems for finite and
infinite urn models}, Ann. Probab. \textbf{36} (2008), 992--1022.
\href{https://doi.org/10.1214/07-AOP350}{doi:10.1214/07-AOP350}.
\bibitem{MS}
M.~Michelen and J.~Sahasrabudhe,
\emph{Central limit theorems and the geometry of polynomials},
J. Eur. Math. Soc. \textbf{28} (2026), 2261--2305.
\href{https://doi.org/10.4171/JEMS/1530}{doi:10.4171/JEMS/1530}.
\bibitem{LongOptimal}
C.~D.~Long, \emph{Optimal Berry--Esseen bounds for bounded-batch discovery},
research draft, November 26, 2026.
\href{https://github.com/long-mathematics/bounded-batch-discovery/blob/8e80e42dacc0b88a515abbc08504e821894f1bbd/papers/optimal_berry_esseen.tex}{Source at revision \texttt{8e80e42}}.
\bibitem{LongQuantitative}
C.~D.~Long, \emph{Further quantitative bounds for bounded-batch discovery},
research draft, November 26, 2026.
\href{https://github.com/long-mathematics/bounded-batch-discovery/blob/8e80e42dacc0b88a515abbc08504e821894f1bbd/papers/quantitative_extensions.tex}{Source at revision \texttt{8e80e42}}.
\end{thebibliography}
\end{document}